\documentclass[a4paper,11pt]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{193D60}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from a Clock, a Swap and a Replay Test},pdfsubject={Operational quantum theory, local tomography and exact control},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\E}{\mathbb E}
\newcommand{\vol}{\mathcal S}
\newcommand{\HH}{\mathcal H}
\newcommand{\PU}{\mathrm{PU}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\gm}{\mathfrak g}
\newcommand{\km}{\mathfrak k}
\newcommand{\UU}{\mathrm U}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from a Clock,\\[.18em] a Swap and a Replay Test}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Can a local readout reveal the number of independent parameters of a joint state? On two copies of a system $X$, we apply a random sequence of waits and swaps twice in the same order. We divide the final probability difference between two preparations by its nonzero initial value. Visibility means that for every nonzero joint state difference and every nonconstant joint binary test, some sequence gives a nonzero signal. Under this assumption a single contrast, which may be local, suffices to determine the joint dimension whenever the Ces\`aro mean of the expected signed ratio is positive. The mean then equals $1/(d_{XX}-1)$, where $d_Y$ denotes the real dimension of the state span of $Y$. A value above $1/d_X^2$ forces local tomography on that pair. At equality a pair of rebits has one hidden coordinate. Across a cofinal family the non-strict bound suffices. In our finite-dimensional causal framework, the existence of continuous clocks satisfying visibility and this family bound characterizes complex quantum theory with all finite instruments. We construct such clocks in every dimension. Weak damping shows why noisy data at bounded lengths cannot certify the exact limit.
\end{abstract}

\section{What can a repeated sequence measure?}\label{intro}
A qubit has three independent state parameters. A pair has fifteen. The second count follows from the first if products of local measurements determine joint states. How could we test this assumption in a theory whose composition rule we do not yet know?

Consider two preparations that give different probabilities for one outcome. On each trial choose a sequence of waits and swaps by tossing a fair coin at every step. Apply the sequence twice, in the same order, without resetting the system in between. Then measure the outcome. What fraction of the initial contrast between the preparations survives?

The choice to reuse the sequence matters. Under a visibility condition specified below, two independently drawn sequences wash out the mean contrast. Repeating the same sequence can leave a positive fraction. Its reciprocal then counts the parameters of the joint state, even those that products of local measurements might miss. We exhibit clocks for which the fraction is $1/15$ for two qubits and $1/9$ for two rebits. In the latter case products of local tests detect only eight of the nine independent parameters.

\subsection{Systems and the experiment}\label{setting}
We work in a finite-dimensional causal operational theory. We use the operational conventions of \cite[Appendix A]{nak} with the following assumptions. Each system type $X$ has a compact convex set $\Omega_X$ of normalized states. Each point is an available deterministic preparation, also for composite types. The cone $C_X$ generated by this set is proper in its real span $V_X$. The unique deterministic effect $u_X$ gives $\Omega_X=\{x\in C_X:u_Xx=1\}$. Write
\[
 d_X=\dim_{\R}V_X,\qquad W_X=\ker u_X .
\]
Instruments have finitely many outcomes. Each branch, or \emph{event}, acts on states by a positive linear map. On a normalized input the output is a subnormalized state of weight equal to the outcome probability. An \emph{effect} has trivial output. A \emph{channel} is deterministic. Effects separate states, and grouping the remaining outcomes puts any effect in a binary test. We identify events by their action in all experiments, including those with untouched auxiliary systems. Action on a register alone need not determine action on extensions.

We allow sequential and parallel composition, independent preparations, discarding, the trivial type, coarse-graining, conditioning on recorded outcomes and finite classical randomization with arbitrary probabilities. Permutations and regroupings are reversible physical identifications natural with respect to local events. This naturality and the interchange law $(a\otimes b)(c\otimes d)=(ac)\otimes(bd)$ hold for composable events even on correlated inputs. Parallel composition $\otimes$ is bilinear on events, probabilities factor on independent trials, and $u_{XY}=u_X\otimes u_Y$. No tensor product of state spaces is assumed. On some register a binary test accepts one state with certainty and rejects another with certainty. An instrument is \emph{actual} if one finite procedure realizes its branches jointly at the stated probabilities. We assume neither closure of the instrument sets nor the ability to promote an arbitrary successful event to a deterministic operation.

A \emph{clock} is a family of actual channels $T_t$ for $t\ge0$ with $T_0=I$ and $T_{s+t}=T_sT_t$, continuous as linear maps on the register. The clock may couple the two copies. No inverse is assumed available. All memory carrying input information between steps belongs to the register. A finite external instruction list of arbitrary length is drawn independently of the input before the trial and may be reused. Autonomous implementation of the protocol is not assumed.

Call a collection of nontrivial types ($d_X>1$) \emph{cofinal} if each type occurs as a tensor factor of some member. For a tested $X$ let $B=XX$, $r=d_X$ and $m=d_B-1$. The clock may depend on $X$. Our two sampled instructions on $B$ are $T=T_1$ and the swap $\Sigma$. A word $a_1,\ldots,a_j$ acts by $G_j=a_j\cdots a_1$, with $G_0=I$. The letters are sampled independently with equal probabilities.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 lab/.style={font=\small\sffamily,text=ink},
 gate/.style={draw=action,rounded corners=2pt,fill=action!5,minimum height=7mm,minimum width=3.4cm,font=\small,text=action}]
\node[lab,anchor=east] at (1.3,0) {input $\rho$ or $\sigma$};
\node[gate] (aa) at (3.7,0) {$a_1,\ldots,a_j$};
\node[gate] (bb) at (8.7,0) {$a_1,\ldots,a_j$};
\draw[->,ink] (1.4,0)--(aa.west);
\draw[->,ink] (aa.east)--(bb.west);
\draw[->,ink] (bb.east)--(11.15,0) node[right,lab] {test $b$};
\node[lab] at (3.7,-.65) {random word};
\node[lab] at (8.7,-.65) {same word};
\draw[->,action,densely dashed] (aa.north)--++(0,.4)-|(bb.north);
\node[font=\footnotesize\sffamily,fill=white,text=action] at (6.2,.75) {recorded instructions};
\end{tikzpicture}
\end{center}
\noindent The instructions have \emph{visibility} if, for every nonzero difference $x=\rho-\sigma$ of states on $B$ and every nonconstant binary effect $b$ on $B$, there exists a word $g$ with $bgx\ne0$. The word may depend on both $x$ and $b$.

For one pair with $bx\ne0$, define the signed replay ratios
\begin{equation}\label{replay}
 R_j(b,x)=\E\,\frac{bG_j^2x}{bx},\qquad
 R_X(b,x)=\lim_{N\to\infty}\frac1N\sum_{j=0}^{N-1}R_j(b,x).
\end{equation}
The square denotes composition, with no intermediate readout. The expectation is over words of fixed length $j$, followed by the Ces\`aro mean over lengths. Section~\ref{signal} proves that this limit exists.

The numerical threshold uses one contrast per tested square. For example, take $x=(\rho_1-\sigma_1)\otimes\eta$ and $b=e\otimes u_X$ with $e(\rho_1-\sigma_1)\ne0$. Visibility is a separate hypothesis on \emph{all} joint differences and joint tests for the same two instructions. The value of one replay ratio alone cannot establish visibility. Sampling uses only $T_1$ and $\Sigma$. Exact control also uses the availability of the intermediate waits $T_t$.

Visibility excludes clocks commuting with $\Sigma$, including identical independent waits. Indeed, both swap eigenspaces in $W_B$ would be invariant. Each is nonzero by taking marginals of $w\otimes\eta\pm\eta\otimes w$ with $0\ne w\in W_X$, $\eta\in\Omega_X$. Section~\ref{signal} shows why this prevents visibility.

\Needspace{11\baselineskip}
\subsection{Main results}
Full quantum theory on the given types means compatible complex matrix state spaces with the usual tensor products. For each finite outcome set the actual instruments must be exactly the families of completely positive maps whose sum preserves trace, with the specified probabilities. The types need not realize every Hilbert dimension.

\begin{theorem}[Reconstruction by replay]\label{main}
The following are equivalent.
\begin{enumerate}
\item The theory is full finite-dimensional complex quantum theory on its types.
\item There is a cofinal collection of types $X$ such that each $XX$ admits a clock for which $T_1,\Sigma$ have visibility and, for one contrast on that square with $bx\ne0$,
\begin{equation}\label{threshold}
                         R_X(b,x)>1/r^2 .
\end{equation}
\item Condition 2 holds with $\liminf_{j\to\infty}R_j(b,x)>1/r^2$ in place of \eqref{threshold}.
\end{enumerate}
On a single visible square, if $R_X(b,x)>0$ for one contrast, each $T_t$ maps $\Omega_{XX}$ onto itself and every contrast with $bx\ne0$ gives the same value
\begin{equation}\label{dimension}
 \boxed{\displaystyle R_X(b,x)=\frac1{d_{XX}-1}} .
\end{equation}

For each square in condition 2 there is an integer $L_X$ such that every unitary conjugation on that square is a product of $L_X$ operations chosen from $\{\Sigma\}\cup\{T_t:0\le t\le1\}$. The times may depend on the target. For this alphabet the shortest length whose products contain a nonempty open set in the projective unitary group is $2m-1$, where $m=d_{XX}-1$. This is a local length. The length $L_X$ for the whole group may depend on the clock.
\end{theorem}

The factor $r^2$ counts product coordinates including normalization. Linear independence of products of local state bases follows by testing with products of spanning local rows. Hence $d_{XX}\ge r^2$. In \eqref{dimension} the strict inequality \eqref{threshold} leaves only $d_{XX}=r^2$. We write $R_X$ when the contrast is understood. On a visible square, $R_X=1/r^2$ gives exactly one hidden coordinate. Across a cofinal family even the non-strict bound suffices (Corollary~\ref{slack}).

Local tomography means that products of local tests distinguish joint states on every pair. To state the role of volume preservation, define
\[
 \vol_X=\{M:X\to X\text{ an actual channel with }|\det(M|_{W_X})|=1\}.
\]
We use the topology of linear maps on isolated states. A nonconstant continuous control on a closed interval gives a nonsingleton compact connected set.
\begin{theorem}[Volume and exact control]\label{volume}
Full complex quantum theory is equivalent to local tomography together with both of the following conditions.
\begin{enumerate}
\item On each type $T$ of a cofinal collection, a finite list in $\vol_T$ acts irreducibly over $\R$ on $W_T$.
\item On at least one type $A$, the set $\vol_A$ contains a compact connected subset with at least two elements.
\end{enumerate}
Under local tomography and condition 1, if some $\vol_A$ is infinite, the complex state spaces and tensor products still follow, and actual unitary conjugations are dense on a cofinal family.
\end{theorem}

\noindent Section~\ref{signal} derives local tomography and both control conditions from replay. Sections~\ref{geom} and~\ref{actual} prove Theorem~\ref{volume}. Section~\ref{clock} constructs clocks for the converse in Theorem~\ref{main}. Appendix~\ref{program} treats the weaker conclusion available from dense control alone.

\subsection{Relation to earlier work}
Wolf and P\'erez-Garc\'ia \cite{wolf} infer dimension bounds from a time series. Lismer et al.\ \cite[Section~III.5]{lismer} test tomographic locality by comparing the effective ranks of probability tables for product and joint procedures. Our dimension test uses one dynamical contrast under a separate assumption of joint visibility.

In probabilistic theories, M\"uller, Dahlsten and Vedral \cite[Lemma~13]{mdv} relate the average of a \emph{squared readout} to purity and dimension under a compact group action. Here we read out a \emph{squared transformation}. There is a close quantum precedent. For a Haar unitary on $\C^n$, $n\ge2$, Liao and Galitski \cite[Eq.~(5) and Eqs.~(S9)--(S11)]{liao} give the coefficient $(K(t)-1)/(n^2-1)$ on a state difference. At $t=2$ the spectral form factor is $K(2)=2$. Thus the quantum value $1/(n^2-1)$ is already implicit in that calculation.

Two mathematical ingredients are classical. The constant-spectral-radius theorem of Protasov and Voynov \cite{pv} gives the relevant rigidity of matrix semigroups. The Haar average of a square in an irreducible complex representation follows from the Frobenius--Schur indicator \cite[Section~6.2]{fs} and the word integral in \cite[Theorem~3.1 and Lemma~3.2]{word}. Our starting point is a pair of channels, with neither a group action nor a tensor-product dimension given. We deduce a compact group from visibility and survival of the mean. Working over the reals then lets the sign select the dimension formula without assuming complex irreducibility.

Earlier reconstructions use reversible dynamics and subspaces \cite{mm}, a prescribed local quantum structure \cite{torre}, or purification \cite{nak,cdp,ordinary}. The single-orbit criterion of \cite{orbit} uses pure products and covariance. Wilce \cite[Theorem~5]{wilce} obtains homogeneity and self-duality for an irreducible model with additional hypotheses including a strong conjugate and a filtering condition. Barnum, Ududec and van de Wetering \cite[Theorem~54]{buw} obtain simple complex matrix algebras from homogeneity, continuous pure-state transitivity and local tomography.

Here irreducibility on the space of state differences, familiar from \cite[Lemma~6]{mdv}, is required on a cofinal family. We use it first to derive homogeneity of the dual cone from physical channels, then to identify the matrix field without a pure-state transitivity assumption. The last step establishes joint availability of all instrument branches with their prescribed probabilities. The reconstruction theorem of \cite{densegeometry} enters only the application in Appendix~\ref{program}.

\section{Survival of a signal and the dimension formula}\label{signal}
Work first on any nontrivial finite register. Let $W$ be its difference space of dimension $m$. Write $A_a$ for the restrictions to $W$ of a finite list of channels, sampled independently with probabilities $p_a>0$. In this section $G_j$ also denotes the restricted product. Every direction in $W$ occurs up to scale as a difference of normalized states, by taking small perturbations of a relative interior point. Every nonzero real linear functional (row) on $W$ is proportional to a binary outcome restricted to $W$. Indeed, expand an extension in physical outcomes, replace terms with negative coefficients by positive multiples of complementary outcomes on $W$, and normalize the coefficients by randomization.

Consequently visibility is equivalent to real irreducibility. For each $x\ne0$ the span of its word orbit is invariant. If this span is proper, some physical row detects none of it. Conversely any common nontrivial proper invariant subspace gives such a failure. For fixed $x$, the spans of $gx$ over words of lengths at most $k$ grow strictly until invariant, so a word of length at most $m-1$ suffices for each pair when visibility holds. The register may have states invisible to all products of local tests.

\subsection{The second moment of a random word}

\begin{lemma}[A dichotomy for random products]\label{survive}
Suppose each $A_a$ is invertible as a linear map, and the actions on $W$ are irreducible. Either all letters map the normalized state space onto itself, or $\E\|G_j\|_F^2$ decays exponentially in $j$. Here $\|\cdot\|_F$ denotes any fixed Euclidean Frobenius norm.
\end{lemma}

This dichotomy also follows from \cite[Theorem~2]{pv}. All words are nonexpansive for the norm with unit ball $\Omega-\Omega$. If one word has spectral radius below one, some power contracts strictly. Sampling independent blocks of that length gives a strict contraction in mean square. Otherwise the semigroup has constant spectral radius one and the nonsingular generators are simultaneously conjugate to orthogonal matrices. We include a proof using only the second moment.
\begin{proof}
The difference body $K=\Omega-\Omega$ is a compact symmetric neighborhood of zero in $W$ with $G_j K\subseteq K$ for every product. Thus all products are uniformly bounded. For the positive linear map
\[
 L(H)=\sum_a p_a A_a^{\mathsf T} H A_a
 \quad\text{one has}\quad
 L^j(I)=\E\,G_j^{\mathsf T}G_j .
\]
The uniform bound on products makes $L$ power bounded. Its Ces\`aro means converge by finite-dimensional Jordan form. Let $H$ be their limit on $I$. If $H=0$, some $k$ has $\Tr L^k(I)<1$, whence $L^k(I)\preceq cI$ for a $c<1$. Iterating and bounding the finitely many remainders gives exponential decay.

Otherwise $H\succeq0$ is nonzero and $L(H)=H$. Its kernel is invariant under each letter, so $H$ is positive definite. Maximize $v^{\mathsf T}Hv$ on $K$. Every letter sends a maximizer to a maximizer, since the weighted average of the image values is the maximum itself. These vectors span $W$ by irreducibility. Fix one letter $A$ and a maximizer $v$. The sequence
\[
             (A^jv)^{\mathsf T}H(A^jv)-v^{\mathsf T}Hv
\]
vanishes for $j\ge0$. It is a matrix coefficient of the powers of $(A\otimes A)\oplus 1$ and hence satisfies a linear recurrence with nonzero constant coefficient by Cayley--Hamilton. It vanishes also for all negative $j$. The inverse powers are therefore bounded on a spanning set. Bounded powers in both directions imply $|\det A|=1$. This is the affine volume ratio of the image of $\Omega$ to $\Omega$. A proper compact convex subset omits a relatively open portion of positive volume, proving surjectivity.
\end{proof}

Linear invertibility here is automatic for a continuous clock. For fixed $t$, the matrix $T_{t/k}$ is close to the identity for large $k$ and its $k$th power is $T_t$. For arbitrary channels the hypothesis matters. For an example from the class in \cite[Proposition~8]{pv}, on the square $[-1,1]^2$ take $(x,y)\mapsto(x,x)$ and $(x,y)\mapsto(y,-y)$. Both can be implemented by reading a coordinate and preparing a vertex. Their image and kernel lines show that they have no common invariant line. Every nonempty product has squared Frobenius norm two and rank one.

\begin{proposition}[Signed replay]\label{signed}
For the random products above the limit in \eqref{replay} exists even without visibility. Under the hypotheses of Lemma~\ref{survive}, a positive value for one contrast implies that all letters preserve volume and that the limit is $1/m$ for every contrast with nonzero denominator.
\end{proposition}
\begin{proof}
The tensor product here is the algebraic tensor product of real vector spaces. It makes no assumption about the dimension of any physical composite. The operator $P=\sum_a p_a A_a\otimes A_a$ has bounded powers since $P^j=\E(G_j\otimes G_j)$. A fixed linear contraction $\mathcal L$ satisfies
\[
       \mathcal L(g\otimes g)_{il}=\sum_k (g\otimes g)_{ik,kl}=(g^2)_{il}.
\]
The Ces\`aro limit of $P^j$ gives existence. Since $|bG_j^2x|\le\|b|_W\|\,\|x\|\|G_j\|_F^2$, the decay alternative is impossible for positive replay.

Each letter now maps the difference body $K$ onto itself. Its linear symmetry group is compact because the maps and their inverses are uniformly bounded. In this group recurrence approximates each inverse by positive powers. Hence the closure $H$ of the word semigroup on $W$ is a compact group. Use an invariant inner product on $W$. A fixed vector of the average of the orthogonal operators $A_a\otimes A_a$ is fixed by each, by equality in the norm inequality. The common fixed space has invariant orthogonal complement. Hence the Ces\`aro projection is
\[
       \Pi=\int_H g\otimes g\,\dd g
\]
for normalized Haar measure. Contraction is independent of the basis because it sends $g\otimes h$ to $gh$. After contraction, $J=\int_H g^2\,\dd g$ commutes with $H$ by conjugation invariance and is self-adjoint by inversion invariance. Real irreducibility gives $J=cI$.

Let $F$ flip the factors of the mathematical tensor square $W\otimes W$. Since $\Tr(F(g\otimes g))=\Tr(g^2)$, the two eigenspaces of $F$ give
\begin{equation}\label{indicator}
 mc=\Tr(F\Pi)
 =\dim(\mathrm{Sym}^2 W)^H-\dim(\textstyle\bigwedge^2 W)^H
 =1-\dim(\textstyle\bigwedge^2 W)^H .
\end{equation}
Invariant symmetric tensors correspond to self-adjoint matrices in the commutant and thus form a line. Positivity of $c$ now forces the second dimension to vanish. This proves the assertion without an assumption of absolute irreducibility.
\end{proof}

\paragraph{Why the second run must use the same word.}
Let $G'_j$ be an independent draw and put $\bar A=\sum_a p_aA_a$. Then $\E(G'_jG_j)=\bar A^{2j}$. Under the hypotheses of Lemma~\ref{survive} with $m\ge3$ this mean decays exponentially. In the decay case this follows from Cauchy--Schwarz. In the other case use the invariant inner product. If $\bar A$ had an eigenvalue of modulus one, equality in the triangle inequality would give each letter the same complex eigenvector with that eigenvalue. Its real and imaginary parts span a nonzero invariant subspace of real dimension at most two. This contradicts visibility. For a repeated word the two runs share the same randomness, which replaces $\bar A\otimes\bar A$ by $P$ in the second moment.

\paragraph{A finite-length identity.}
With calibrated matrices let $B_P$ be zero on $\ker(I-P)$ and equal to $(I-P)^{-1}$ on $\operatorname{im}(I-P)$. Power boundedness makes these subspaces complementary. Writing $\Pi$ for the Ces\`aro projection also in the nonorthogonal case gives
\begin{equation}\label{finite}
 \frac1N\sum_{j<N}P^j-\Pi=\frac{(I-P^N)B_P}{N}.
\end{equation}
This follows by summing a geometric progression on the image. For $\varphi(Z)=b\mathcal L(Z)x/(bx)$ the absolute error of the averaged replay ratio is at most
$\|\varphi\|(1+\sup_j\|P^j\|)\|B_P\|/N$. The constant can depend strongly on the clock.

\subsection{From the threshold to local tomography}\label{padding}
We now prove the reconstruction direction of Theorem~\ref{main}, using Theorem~\ref{volume} only after establishing its tomography hypothesis. The lower limit condition implies the mean condition by averaging. First consider any one visible square with positive replay. Proposition~\ref{signed} gives \eqref{dimension} and volume preservation of $T_1$, without any threshold or assumption about other systems. For $0\le t\le1$ the equality $T_1=T_{1-t}T_t$ and the volume bound by one for each factor imply that $T_t$ preserves volume. The semigroup law extends this to every time. As in Lemma~\ref{survive}, each of these waits maps the state space onto itself. The arc is nonconstant, since otherwise the involution $\Sigma$ alone would act irreducibly on a real space of dimension $m\ge3$.

Now assume condition 2. By \eqref{threshold}, $r^2\le d_{XX}<r^2+1$. Product states therefore span on each tested square, and products of physical rows separate states there. For any $Y,Z$ choose a tested $X$ containing $YZ$. For $L=Y,Z$, let $i_L:L\to X$ insert fixed independent blanks on the complementary factors and let $r_L:X\to L$ discard them. We have $r_L i_L=\id_L$ as events. Put $P=i_Y\otimes i_Z$. For effects $e,f$ on $X$, circuit interchange gives
\[
   (r_Y\otimes r_Z)P=\id_{YZ},\qquad
   (e\otimes f)P=(ei_Y)\otimes(fi_Z).
\]
These identities hold on all $YZ$ inputs before tomography on $YZ$ has been proved. If two states agree on products of local tests, the second identity makes their images agree on all product tests on $XX$. The images coincide by tomography on $XX$. The first identity then recovers equality of the original states.

The tested squares form a cofinal family. Their two letters satisfy condition 1 of Theorem~\ref{volume}, and the actual arc on any one of them supplies condition 2. That theorem gives the full theory. Section~\ref{actual} also establishes the control lengths. Section~\ref{clock} constructs the required clocks in quantum theory.

\section{How volume preservation determines the state spaces}\label{geom}
We now prove the geometric part of Theorem~\ref{volume}, taking local tomography as a hypothesis. First, irreducibility and one infinite group closure force the normalization row to move in every direction under infinitesimal filters. This makes the dual cone homogeneous. We then use the invariant kernel of a homogeneous cone to obtain a symmetric cone, and compare a system with its square to select the complex field.

\subsection{Infinitesimal filters}
Products of local state bases are independent and local tomography gives $V_{XY}=V_X\otimes V_Y$. This also fixes the action of each event on extensions by linearity. Put $\cQ(X,Y)=\overline{\{\lambda M:\lambda\ge0,\ M:X\to Y\text{ an actual event}\}}$. Randomization makes the rescaled set convex. These cones are stable under sequential and parallel composition by continuity. Set
\[
 G_X=\{g\in\mathrm{GL}(V_X):g,g^{-1}\in\cQ(X,X)\},\quad
 K_X=\{g\in G_X:u_X g=u_X\}.
\]
The group $G_X$ is closed in $\mathrm{GL}(V_X)$ and acts by cone automorphisms. Its subgroup $K_X$ is compact, since maps and inverses send a normalized basis into a compact base. Denote the Lie algebras by $\gm_X,\km_X$ and put $D_X=u_X\gm_X\subset V_X^*$. It contains $u_X$ by scalar dilations. The closure $H_X=\overline{\vol_X}$ is a compact subgroup of $K_X$. Indeed each volume-preserving channel maps the base onto itself, and recurrence puts its inverse in the closure. For a channel $M$ the induced action on $V_X/W_X$ is the identity. Hence $\det M=\det(M|_{W_X})$ and local tomography gives $\det(M\otimes I_Y)=(\det M)^{d_Y}$. In particular $H_X\otimes I_Y\subseteq H_{XY}$, by first lifting actual channels and then taking limits.

We recall the local contraction argument of \cite[p.~7]{densegeometry} and \cite[Eq.~(2)]{orbit}. The inverses used in this argument belong to a closed cone of rescaled maps. Their actual implementation is never assumed.

\begin{lemma}[Local contractions]\label{slice}
For every $X,Y$,
\[
                   \gm_{XY}\subseteq\gm_X\otimes\gm_Y .
\]
\end{lemma}
\begin{proof}
Take $Z\in\gm_{XY}$, a normalized state $\beta$ of $Y$ and a physical effect $b$ with $b\beta>0$. Put $L=(\id_X\otimes b)Z(\,\cdot\,\otimes\beta)$. The corresponding contraction of $\exp(tZ/k)$, divided by $b\beta$, lies in $\cQ(X,X)$ and equals $I+tL/(k b\beta)+O(k^{-2})$. Taking $k$th powers and using both signs of $t$ gives $\exp(tL/(b\beta))\in G_X$. Thus $L\in\gm_X$. For a zero pairing use $(1-\epsilon)b+\epsilon u_Y$ and pass to the limit. The contractions span the dual of $\End(V_Y)$ since the states and physical rows span. Interchanging the roles places $Z$ in
\[
 (\gm_X\otimes\End V_Y)\cap(\End V_X\otimes\gm_Y)=\gm_X\otimes\gm_Y ,
\]
where the equality follows by choosing linear complements.
\end{proof}

\begin{lemma}[All normalization directions]\label{casimir}
Under local tomography, condition 1 of Theorem~\ref{volume} and infinitude of some $\vol_A$, one has $D_X=V_X^*$ for every type $X$.
\end{lemma}
\begin{proof}
The space $D_X$ is invariant under pullback by $H_X$ since $u_XZh=u_X(h^{-1}Zh)$ for $h\in H_X$ and $Z\in\gm_X$. Suppose $D_X$ contains a row outside $\R u_X$. Given any type $Y$, take a tested $T=XYR$. For $Z\in\gm_X$, both $\exp(\pm tZ)\otimes I_{YR}$ belong to the rescaled closure. Thus $D_T$ contains $D_X\otimes u_{YR}$, including a nonconstant row. Since $D_T$ contains $u_T$ and $V_T^*/\R u_T$ is the irreducible dual of $W_T$, we get $D_T=V_T^*$. For any $f\in V_Y^*$ choose $Z\in\gm_T$ with $u_T Z=u_X\otimes f\otimes u_R$. Insert a normalized state on $XR$ and discard $XR$ at the output. Lemma~\ref{slice} gives an element of $\gm_Y$ with normalization row $f$.

Suppose instead $D_X=\R u_X$ everywhere. Then $\gm_X=\R I_X\oplus\km_X$. Choose a tested $T=AB$ with $B$ nontrivial by requiring $T$ to contain two copies of $A$. We claim
\begin{equation}\label{local}
           \km_T=\km_A\otimes I_B+I_A\otimes\km_B .
\end{equation}
The local summands lift to $\km_T$. For a member of $\km_T$ the scalar term in Lemma~\ref{slice} vanishes by normalization. After subtracting its two local terms, the remainder lies in $\km_A\otimes\km_B$. It is symmetric for the product of $K_A$- and $K_B$-invariant inner products, since both local algebras consist of skew-adjoint operators. Its exponential is bounded at all real times by compactness of $K_T$. It must vanish.

We use a single averaged square in place of the full Casimir in \cite[p.~11]{densegeometry} and \cite[Section~2.1]{orbit}. The infinite compact matrix group $H_A$ has positive Lie dimension. Choose $0\ne Z\in(\operatorname{Lie}H_A)\otimes I_B$ and put
\[
 Z_g=gZg^{-1}=X_g\otimes I_B+I_A\otimes Y_g,\qquad
 C=-\int_{H_T}Z_g^2\,\dd g ,
\]
using \eqref{local} and Haar probability. In a $K_T$-invariant inner product $C$ is self-adjoint. It preserves $W_T$ because $u_T Z_g=0$. It commutes with $H_T$, so its eigenspaces on $W_T$ give $C|_{W_T}=cI$ by irreducibility.

Average normalized states over $K_A,K_B$ to get fixed states $\omega_A,\omega_B$. Each $Z_g$ preserves the three nonzero subspaces
\[
 W_A\otimes\R\omega_B,\quad \R\omega_A\otimes W_B,\quad W_A\otimes W_B
\]
of $W_T$, even though $g$ need not preserve them. The trace divided by dimension of $-Z_g^2$ on the third space is the sum of the corresponding values on the first two. Indeed the mixed term has trace zero because $X_g|_{W_A}$ and $Y_g|_{W_B}$ are traceless. Integration gives $c=c+c$. Thus $C$ vanishes on $W_T$, and it also kills $\omega_A\otimes\omega_B$. This contradicts $\Tr C=-\Tr Z^2>0$, since $Z$ is nonzero and skew-adjoint.
\end{proof}

\subsection{From the dual orbit to complex matrices}
\begin{proposition}[Geometry and dense control]\label{geometry}
Under the assumptions of Lemma~\ref{casimir}, the state spaces and their products are compatibly complex quantum. For the type $A$ with infinite $\vol_A$, each tested $T$ containing $A$ has $H_T=\PU(\HH_T)$ in conjugation coordinates.
\end{proposition}
\begin{proof}
The orbit $u_XG_X$ is open in $\inter C_X^*$ by Lemma~\ref{casimir} and the differential at the identity. It is relatively closed there. Indeed, if $u_Xg_n\to f$ in the interior, then for some $\alpha,\beta>0$ we have $\alpha u_X\le u_Xg_n\le\beta u_X$ eventually. The upper bound controls the images of a normalized basis. The lower bound composed with $g_n^{-1}$ gives $u_Xg_n^{-1}\le\alpha^{-1}u_X$, bounding inverse images as well. A common subsequence of maps and inverses therefore converges to a mutually inverse pair in the rescaled closure. Connectedness of the dual interior now proves transitivity. The closed cone of rescaled effects contains $u_XG_X$, so it equals $C_X^*$. For arbitrary $X,Y$ and $f\in C_X^*,h\in C_Y^*$, approximate $f,h$ by rescaled effects. Their products are nonnegative on every joint state. Hence $f\otimes h\in C_{XY}^*$, even if neither row is available as a test.

\smallskip\noindent\emph{An invariant symmetric cone.}
Fix a nontrivial $X$ and take one tested type $T$ containing $A$, $XX$ and, as separate factors, five copies of a register with two perfectly distinguishable states. The preceding argument gives homogeneity of $C_T^*$. In Vinberg's representation choose coordinates taking $u_T$ to the algebra unit, possible by transitivity. Let $U$ be the Hermitian subspace of the Vinberg kernel. It contains the diagonal spaces, $C_T^*\cap U$ is homogeneous and self-dual in $U$, and the unit stabilizer preserves this subcone \cite[Propositions~33 and 35, Theorem~36]{buw}. The kernel cone spans $U$ and the diagonal contains $u_T$. Rank one would give a ray. Consequently
\[
 0\ne U/\R u_T\ \subseteq\ V_T^*/\R u_T\simeq W_T^*
\]
is invariant under pullback by $H_T$. Irreducibility forces equality. The dual cone is thus symmetric, and so is its dual $C_T$.

By the classification of symmetric cones \cite{fk}, the simple summands have connected pure-state sets (points, projective spaces, spheres or the Cayley plane). In a direct sum these sets are precisely the connected components of the pure states. Automorphisms of the base permute the components and their spans. The base cannot be a simplex, since $H_T$ contains the infinite group $H_A$ acting on its own factor. If there were several summands, the subspace of vectors with zero normalization in each block would be nonzero, proper in $W_T$ and invariant under $H_T$. Thus $C_T$ is simple.

The five registers give $32$ perfectly distinguishable states by using product tests and fixing all other inputs. These states are linearly independent, excluding the $27$-dimensional exceptional cone. A ball cannot have three perfectly distinguishable states, since a nonconstant accepting effect would vanish on two distinct states in a strictly convex base. This leaves positive matrices over $\mathbb F=\R,\C$ or $\mathbb H$. Conjugation by the positive square root of the matrix defining the normalization row puts that row in trace form, with real trace in the quaternionic case.

\smallskip\noindent\emph{A system and its square inside one matrix cone.}
In any composite $LY$, the fiber over a pure marginal $y$ of $Y$ is a face, since every decomposition must preserve that marginal. It consists exactly of $x\otimes y$ with $x\in\Omega_L$. Indeed, if the other marginal is $x$, conditioning on an effect $a$ of a binary test on $L$ gives a substate of $y$. Purity makes it $(ax)y$. Products of tests now identify the state by local tomography. This also shows that a product of pure states is pure. Every face of a matrix state space is a matrix state space on a subspace over the same field. Indeed the support of a relative interior point contains the support of every member, by extending each segment through that point. Conversely every density matrix on this support is dominated by a positive multiple of that point and hence belongs to the face.

Apply this observation to the factors $X$ and $XX$ of the \emph{same} tested type $T$. Their cones are matrix cones over the same field. Let $a\ge2$ be the matrix size for $X$. Products of the $a$ coordinate projections give $a^2$ pure states on $XX$. The corresponding product dual rows distinguish them and sum to the unit. They need only be positive, whether or not physically available. The $a^2$ pure states have mutually orthogonal supports, since a positive contraction accepting one vector and rejecting another has them in different eigenspaces. The sum of these states, $I_a\otimes I_a$, is interior in $C_{XX}$. Indeed, every positive product is dominated by a multiple of that sum by bilinearity and positivity. A supporting row vanishing there would vanish on all products, which span. Therefore the matrix size on $XX$ is exactly $a^2$. With $k=\dim_{\R}\mathbb F$ and $D_k(a)=a+ka(a-1)/2$, local tomography gives
\[
  0=D_k(a^2)-D_k(a)^2=\tfrac14 k(2-k)a^2(a-1)^2 .
\]
Hence $k=2$. Compare the rank and dimension argument in \cite[Appendix~A.2]{buw}.

As $X$ was arbitrary, each nontrivial type has a single complex matrix cone. A one-dimensional span gives the scalar cone.

\smallskip\noindent\emph{One orientation for each input.}
Nakahira \cite[Lemmas~44 and~70, Appendix~J]{nak} establishes the operational product representation. We give a proof of the two-factor form using fixed-marginal faces and Wigner's theorem. See also \cite[Lemma~25]{ordinary}. Let $X,Y$ have matrix sizes $a,b$. Their joint size is $ab$ by local tomography. Denote the product in the chosen trace coordinates by $P$ and write $p_x=xx^*$ for a unit vector $x$. For a fixed pure input on one side, the map on the other side is an affine bijection onto a matrix face. Such a bijection preserves the trace norm of differences, since its linear extension preserves in both directions the minimum of $\Tr(A+B)$ over $A,B\ge0$ with $A-B$ equal to the difference. For pure inputs the norm is $2\sqrt{1-|\langle x,x'\rangle|^2}$. Wigner's theorem \cite{barg} therefore implements the slice by a linear or conjugate-linear isometry onto its support.

For $a\ge2$ choose three pure projections $p,q,r$ on $X$ with nonreal $\Tr(pqr)$, for instance the rays of $e_1,e_1+e_2,e_1+\ii e_2$. The trace of the product of their three images is either this number or its conjugate. It varies continuously with the pure input on $Y$, so connectedness fixes the choice. After transposing the input coordinates of $X$ if necessary, all these slices are linear on rays.

For an orthonormal basis $(e_j)$ of $\HH_Y$, the faces with these marginals have orthogonal supports, as the positive product rows $u_X\otimes\Tr(p_{e_j}\,\cdot\,)$ distinguish the faces. A single output unitary therefore gives $P(p_x,p_{e_j})=p_x\otimes p_{e_j}$ for every $x,j$. For fixed $x$ the support of the opposite slice has dimension $b$ and contains $x\otimes e_j$ for every $j$. Hence
\[
                  P(p_x,p_y)=p_x\otimes p_{z(x,y)} .
\]
For fixed $y$ the support has dimension $a$, spanned by $e_i\otimes z(e_i,y)$ as $i$ varies. Taking $x$ with all entries nonzero shows that all $z(e_i,y)$ lie on the same ray. The formula now gives that ray for every $x$. Applying the slice result once on $Y$ and absorbing its unitary proves the two-factor form
\[
 P(A,B)=U_{XY}\big(\tau^{p_{XY}}A\otimes\tau^{q_{XY}}B\big)U_{XY}^* ,
\]
back in the original coordinates, with $\tau$ transposition and exponents modulo two. For size one the relevant transpose is trivial.

\smallskip\noindent\emph{Agreement across types.}
We use the common reference system of \cite[Appendix~J]{nak} and \cite[Lemma~25]{ordinary}. Fix a nontrivial type $R$ and set $t_X=p_{RX}+q_{RX}$ for every nontrivial type, composites included. In any grouping of $R,X,Y$ the product map is, up to an output unitary, a tensor of three transposes with exponents zero or one. Changing the grouping is a physical order isomorphism on the outputs. Products span, so after removing unitaries the differences of the two exponent lists must act positively on all matrices. Two unequal differences on nontrivial positions would partially transpose a maximally entangled two-level projector, producing an eigenvalue $-1/2$. Thus the relative parity of any two nontrivial positions is independent of grouping.

For $R,X$ compare $R(XY)$ with $(RX)Y$, and for $R,Y$ compare it with $(RY)X$. This gives $t_{XY}+p_{XY}=t_X$ and $t_{XY}+q_{XY}=t_Y$ whenever the corresponding input is nontrivial. Transposing each type's coordinates by $t_X$ removes both input signs simultaneously. Distinct positions suffice even when the types coincide. The argument uses only a coordinate change. Iterating the pair identifications is consistent on larger products. After the prescribed regrouping or permutation the identifications agree on all product states, which span by local tomography. Phases of the implementing unitaries have no effect on conjugation.

\smallskip\noindent\emph{Dense unitary control.}
To make the use of those coordinates explicit, let $S_X$ denote the chosen single-type representations. In pair coordinates $\widetilde S_{XY}=\Ad_{U_{XY}^*}S_{XY}$ the fixed output unitary in the product formula is removed. Products span the joint space, so for any event $M:X\to Z$,
\[
 \widetilde S_{ZY}(M\otimes\id_Y)\widetilde S_{XY}^{-1}
       =(S_Z M S_X^{-1})\otimes\id .
\]
Discarding similarly becomes partial trace. These identities extend by continuity to the rescaled closure. This is a coordinate choice and requires no physical implementation of $U_{XY}$.

For $M\in\vol_X$, both $M$ and its inverse in the closure are completely positive. Indeed, the maximally entangled state on $XX$ tests complete positivity in these coordinates. Both maps preserve trace. For Kraus operators $A_i,B_j$ of the channel and its inverse the rank-one Choi matrix of the identity gives $B_jA_i\in\C I$ for all $i,j$. Some product is nonzero. Fixing that invertible $B_j$ shows all $A_i$ are proportional, so the channel is unitary conjugation. Thus $H_T$ is a subgroup of the projective unitary group. For a related scalar-commutant criterion see \cite[Lemma~1]{sk}. Here real irreducibility suffices. The group $H_T$ is infinite since it contains a copy of $H_A$. Being a closed subgroup of a compact Lie group it has positive dimension. Its Lie algebra, identified with a real subspace of traceless Hermitian matrices by multiplication by $\ii$, is invariant under $H_T$. By irreducibility it is the whole algebra. Connectedness of the ambient group gives the result.
\end{proof}

\paragraph{An alternative classification argument.}
The open dual orbit also gives a shorter route to the matrix cones using \cite[Lemma~7, Theorem~16 and Lemma~25]{ordinary}. By duality $G_X$ acts transitively on $\inter C_X$. The same holds on $XX$, the swap preserves the joint cone, and every $g\in G_X$ lifts with its inverse by tensoring. Products of states and of dual positives are positive, as proved above. The homogeneous tensor-square theorem therefore gives direct sums of complex matrix cones. The component argument on a tested type containing $A$ removes the direct sum, and the pure-marginal face argument passes the conclusion to every factor. The compatible-products lemma then gives the same coordinates.

\section{From dense control to actual instruments}\label{actual}
An instrument is a list of branches available together in one physical procedure. Rescaling each branch independently can change its probabilities. We prove the step to deterministic control here. Appendix~\ref{program} treats density alone.

\subsection{An exact control lemma}

D'Alessandro \cite[Theorem~4]{uniform} gives a uniform length bound for nonnegative-time flows from Lie algebra generators. Harrow \cite[Theorem~1(a)]{harrow} proves fixed-length universality in $\PU(d)$ when the available set generates the group and contains a nontrivial one-parameter subgroup. The lemma below uses density of the positive words and a nonsingleton compact connected set. Such a set need not contain a nonconstant path. For the additive counterpart concerning sums of continua in Euclidean space see \cite[Theorem~4]{bjj}. The proof uses finite chains and compactness. We explain the relation to known product-set theorems after the proof.
\begin{lemma}\label{connected}
Let $G$ be a compact connected Lie group of positive dimension with irreducible real adjoint action. Let $A\subset G$ generate a dense semigroup $S$ of positive words. If $A$ contains a nonsingleton compact connected set $C$, there is a finite $L$ with $A^L=G$, where $A^L$ consists of products of exactly $L$ elements of $A$. In particular a dense subsemigroup containing such a $C$ equals $G$.
\end{lemma}
\begin{proof}
Write $l=\dim G$ and fix a bi-invariant Riemannian metric. We will produce an open set inside a \emph{single} compact product of translates of $C$. Only the construction of this open set uses approximating paths.

Fix $c\in C$. For each sufficiently large integer $n$, put $\delta=n^{-2}$, smaller than the injectivity radius and the distance from $c$ to some other point of $C$. For every $\epsilon>0$ there is a finite $\epsilon$-chain in $C$ between the two points, since the chain classes are relatively open and closed. Join consecutive points by shortest geodesics in $G$ and stop at the first distance $\delta$ from $c$. This gives a continuous path $f:[0,1]\to G$ starting at $c$, staying within $\epsilon$ of $C$ and inside the closed $\delta$-ball about $c$.

For each fixed $n$, take a sequence $\epsilon\downarrow0$ along which $\delta^{-1}\log(c^{-1}f(1))$ converges to a unit vector $v_n$. Next pass to a subsequence of integers with $v_n\to v$. By irreducibility the orbit of $v$ spans. Choose $g_1,\dots,g_l$ once so that
\[
 B(t)=\sum_{i=1}^l t_i\Ad_{g_i}v
\]
is invertible. For each such $n$, choose positive words $a_i,b_i$ within $n^{-4}$ of $g_i c^{-1},g_i^{-1}$, respectively, using density. Their representations are fixed independently of $\epsilon$.

Set $p_i(s)=a_i f(s)b_i$ and $X_i(s)=\log p_i(s)$. Uniformly in $s$ we have $X_i(s)=O(\delta)$. Smoothness of the chart and invariance of the metric give
\[
 X_i(0)=O(n^{-4}),\qquad
 X_i(1)=\delta\Ad_{g_i}v_n+O(n^{-4})+o_{\epsilon}(\delta),
\]
where the last term is taken along the sequence for fixed $n$. For $nt_i=k+s$, with $0\le k<n$ integral and $0\le s\le1$, define
\[
 F_i(t_i)=p_i(1)^k p_i(s)p_i(0)^{n-1-k},\qquad
 L(t)=n\log\big(F_1(t_1)\cdots F_l(t_l)\big).
\]
At a subdivision point the two formulas for $F_i$ agree. Combining the powers leaves just $3l$ exponentials with exponents $kX_i(1),X_i(s),(n-1-k)X_i(0)$ of norm $O(1/n)$. The logarithm differs from their sum by $O_l(n^{-2})$, uniformly on the cube. After multiplying by $n$, both the intermediate term and the rounding of $nt_i$ cost $O(1/n)$ per factor. Hence
\[
 \sup_{t\in[0,1]^l}\|L(t)-B(t)\|
 \le O_l(1/n)+l\|v_n-v\|+o_{\epsilon}(1).
\]
Now \emph{fix} $n$ sufficiently large. For all sufficiently small $\epsilon$ on its sequence, $\|B^{-1}L(t)-t\|_\infty<1/4$ throughout the cube. For every $y\in[1/4,3/4]^l$, Brouwer's theorem applied to $t\mapsto y+t-B^{-1}L(t)$ gives $L(t)=B(y)$. The resulting products therefore cover the same open set
\[
 O=\exp\!\left(n^{-1}B\big((1/4,3/4)^l\big)\right)
\]
inside the chart. By replacing each path value with a point of $C$, every point of $O$ lies within $ln\epsilon$ of the fixed compact product $\prod_{i=1}^l(a_i C b_i)^n$. Letting $\epsilon\downarrow0$ puts $O$ inside this product and hence inside $A^N$ for $N=n\sum_i(|a_i|+1+|b_i|)$. Here the bars count letters in the chosen representations. No closure of $A$ is needed.

Finally let $B_G(g,\rho)\subset O$ be an open metric ball. Bi-invariance gives $B_G(g,\rho)^q=g^q B_G(e,\rho)^q$. Subdividing a minimizing geodesic into $q$ equal pieces shows that $B_G(e,\rho)^q=G$ when $q\rho>\operatorname{diam}G$. Thus $A^{qN}=G$ without padding by identities or using inverse letters.
\end{proof}
\paragraph{Relation to product-set theorems.}
In the application $G=\PU(d)$, $d\ge2$, the conclusion of Lemma~\ref{connected} also follows from results of de Saxc\'e and Benoist--de Saxc\'e. In fact, it suffices here that $A$ contain a compact set $C$ of positive Hausdorff dimension. This includes every nonsingleton continuum, since distance from one of its points maps it onto a nondegenerate interval.

Choose a countable dense subset $D$ of $A$ and put $B=C\cup D$. The semigroup $\bigcup_{n\ge1}B^n$ is dense and $\sigma$-compact, hence Borel, even if $A$ has no regularity. Since $G$ is connected and simple, \cite[Corollary~4.5]{saxce} gives this semigroup full Hausdorff dimension. Countable stability puts some $B^n$ above the dimension threshold of \cite[Theorem~1.1]{benoist}. That theorem applies because $G$ is perfect. Thus $B^{np}$ contains an open set for some $p$. The ball argument above gives $A^L=G$ for a single length. Our proof for connected $C$ avoids the dimension-growth and convolution theorems.

\subsection{Exact implementation and control lengths}
\begin{proof}[Proof of Theorem~\ref{volume}]
Take any $X$ and choose a tested $T$ containing both $X$ and the type $A$ of condition 2 as separate factors. Proposition~\ref{geometry} gives dense unitary conjugations on $T$. This density holds on a cofinal family already when $\vol_A$ is infinite, proving the weaker assertion. Tensoring the stipulated compact connected set by identities embeds it in $\vol_T$. Lemma~\ref{connected} applies to the projective unitary group, whose adjoint action is irreducible by simplicity of $\mathfrak{su}(\dim\HH_T)$. All its conjugations are therefore actual. Preparing and discarding the complementary factors implements every unitary on $X$.

For any finite quantum instrument from $X$ to $Y$, write $K_{ia}$ for its Kraus operators with outcome $i$. There are physical flags of every required finite length. Decompose a perfectly distinguishable pair into pure states, select a pure component on each side and take enough products. Their vectors are orthogonal, and the flag measurement compresses to the corresponding coordinate projectors on their span, since an effect with expectation one or zero fixes or annihilates that vector. On $XYF$ extend the isometry
\[
\psi_X\otimes |0\rangle_Y\otimes |0\rangle_F\ \longmapsto\
       \sum_{i,a}|0\rangle_X\otimes K_{ia}\psi_X\otimes f_{ia}
\]
to a unitary. Here $|0\rangle_X,|0\rangle_Y,|0\rangle_F$ denote fixed unit vectors and $f_{ia}$ the readable flags. Read $F$, combine labels with the same $i$, and discard $X$. Any unused flag outcomes have zero weight on the image of the isometry and may be grouped with one of the prescribed outcomes. The compressed flag effects remove all cross terms between different Kraus labels. The resulting branch is $\rho\mapsto\sum_a K_{ia}\rho K_{ia}^*$, and the same calculation tensors with the identity on any reference. Conversely physical branches are completely positive by testing on a copy, and the deterministic sum preserves trace.

In full quantum theory, the conjugation action is irreducible on traceless Hermitian matrices. Take all nontrivial types as the cofinal family. A finite list suffices by choosing a basis of the real linear span of the conjugation maps. A phase rotation supplies a nonconstant compact arc.
\end{proof}

\paragraph{Control by the clock that passed the test.}
Under condition 2 of Theorem~\ref{main}, Section~\ref{padding} and the equivalence just proved give complex coordinates. On each tested square consider only
\[
                 A=\{\Sigma\}\cup\{T_t:0\le t\le1\}.
\]
Its elements preserve volume and hence are unitary conjugations. The generated semigroup has infinite compact group closure. As in Proposition~\ref{geometry}, its nonzero Lie algebra is invariant under both sampled letters, so visibility gives the full projective unitary group. Lemma~\ref{connected} yields $L_X$.

\paragraph{The shortest words with an open image.}
For clocks there is a second proof, which also settles the local length in Theorem~\ref{main}. We adapt the dimension-growth argument in the proof of Krener's accessibility theorem \cite[Theorem~1, pp.~44--45]{krener} to two alternating flows and count swaps separately. For background see \cite{js}. The continuous semigroup extends in the group by inverses to a smooth one-parameter subgroup $T_t=\exp(tZ)$. Here $Z\ne0$ by visibility. Put $Y=\Ad_{\Sigma}Z$. The Lie algebra generated by $Z,Y$ is invariant under $\Ad_{\Sigma}$, which interchanges them, and under $\Ad_{T_1}=\exp(\ad_Z)$. Under the identification by multiplication by $\ii$ these are the two sampled actions on $W_{XX}$. Thus $Z,Y$ generate the full Lie algebra of dimension $m$.

Alternate $Z_1=Z,Z_2=Y,Z_{j+2}=Z_j$ and let $r_k$ denote the maximum differential rank of
\[
 \Phi_k(t)=\exp(t_1 Z_1)\cdots\exp(t_k Z_k),\qquad t\in(0,1)^k .
\]
We have $r_1=1$ and $r_k\le r_{k+1}\le r_k+1$. Suppose $r_{k+1}=r_k<m$. A nonzero minor persists near a point of maximum rank. The constant rank theorem therefore gives a patch on which the image of $\Phi_k$ is a submanifold. At each image point $x$, varying the last parameter gives the tangent vector $xZ_k$. Appending $\exp(sZ_{k+1})$ with $0<s<1$ cannot add rank. Right translation of the enlarged differential back by $\exp(-sZ_{k+1})$ therefore puts $xZ_{k+1}$ in the same tangent space. Both left-invariant fields are tangent throughout this patch, hence so are their brackets. This contradicts generation of the full Lie algebra.

It follows that $r_m=m$. In fact the differential has full rank for almost every choice of the $m$ times. In an invariant frame its determinant is real analytic and nonzero somewhere on the connected parameter cube. Compare the spanning question for alternating Hamiltonians in \cite[Conjecture~I]{lloyd}. The image of $\Phi_m\Sigma^{m-1}$ consists of words $T_{t_1}\Sigma T_{t_2}\cdots\Sigma T_{t_m}$ and contains an open set. The ball argument at the end of Lemma~\ref{connected} again yields a finite global length. Conversely, a pattern of length at most $2m-2$ has at most $m-1$ runs of waits. Merge each run by adding its times. Each pattern then has Haar-null image as a smooth image of a bounded box of dimension less than $m$. There are finitely many patterns. This proves the exact local length $2m-1$. The two discrete instructions alone give only countably many words.

\section{A clock and a swap on two copies}\label{clock}
We now prove the converse in Theorem~\ref{main}. Generic two-qubit universality with access to swaps is studied in \cite[Theorems~2 and~4]{childs} and \cite[Theorem~1]{bauer}. For our converse we need a construction in every dimension and convergence of the expectations at fixed word length as that length grows. An odd sampling period gives the latter property.

\subsection{An odd sampling period}
\begin{lemma}[A periodic quantum clock]\label{period}
For a complex system $X$ of Hilbert dimension $d\ge2$, put $s=d^2$ and $q=2s^3+1$. There exists a unitary clock with $U_{t+q}=U_t$ on $XX$ whose sampled wait and swap act absolutely irreducibly on traceless Hermitian matrices. For this choice $R_j(b,x)\to 1/(s^2-1)$ whenever $bx\ne0$.
\end{lemma}
\begin{proof}
Use $H=\operatorname{diag}(E_j)$ with $E_j=s^2j+j^2$, $0\le j<s$, in an energy basis chosen below. For $i>j$, $E_i-E_j<s^3$. The quotient and remainder upon division by $s^2$ give $i-j$ and $(i-j)(i+j)$, determining the pair. All signed nonzero gaps are therefore distinct modulo $q$ and are separated from zero.

Choose the energy basis so that the Hilbert space swap $S$ has $(SHS)_{ij}\ne0$ whenever $i\ne j$. For a specified pair assign one positive and one negative swap eigenvalue to that coordinate plane, with eigenvectors rotated through $\pi/8$ from the axes. The entry of $SHS$ on the pair is then nonzero, and the remaining eigenvalues can fill the complement. Each required squared modulus is thus a nonzero real analytic function of the basis change on a connected unitary group. Finitely many open dense sets have nonempty intersection.

For $U_t=\exp(-2\pi\ii tH/q)$ consider an endomorphism of the complexified traceless space commuting with $\Ad_{U_1}$ and $\Ad_S$. The gap calculation shows that it commutes with $\ad_H=[H,\,\cdot\,]$ since the spectral subspaces agree, including the diagonal subspace. Conjugating by $\Ad_S$ yields commutation with $\ad_{SHS}$. The Lie algebra generated by $H,SHS$ over $\C$ contains every off-diagonal matrix unit. This is the usual separation of root spaces by transition frequencies \cite[Theorem~2]{altafini}. Here distinctness modulo $q$ makes the argument work with a single sampled wait. Polynomial projections in $\ad_H$ applied to $SHS$ isolate these nonzero entries. Their commutators give all traceless diagonal matrices. Since $[\ad_H,\ad_B]=\ad_{[H,B]}$, our endomorphism commutes with the adjoint action of $\mathfrak{sl}_s(\C)$. Simplicity and Schur's lemma give a scalar commutant. Orthogonality on the real space gives absolute irreducibility and no invariant alternating tensor. Equation~\eqref{indicator}, applied to the compact group generated in closure, gives $1/(s^2-1)$.

Finally the two orthogonal operators defining the second moment $P$ have orders dividing $q$ and $2$. A complex eigenvector of their average with eigenvalue of modulus one is an eigenvector of each with that same eigenvalue, by equality in the triangle inequality. Coprimality leaves only $1$ on the unit circle. Power boundedness excludes a nontrivial Jordan block there. Consequently $P^j\to\Pi$ and the contraction gives the claimed ordinary limit.
\end{proof}

\paragraph{An explicit pair of qubits.}
A smaller odd sampling period is possible for $s=4$. Take energies $(1,2,4,8)$ and $q=17$. In this basis prescribe $S=I-\mathbf 1\mathbf 1^{\mathsf T}/2$, where $\mathbf 1$ has four entries equal to one. The eigenvalue multiplicities are $3,1$, as required for a swap. The positive gaps are $1,2,3,4,6,7$, and every off-diagonal entry of $SHS$ is $15/4-(E_i+E_j)/2\ne0$. On the tensor square of the complexified traceless space the unit wait fixes $3^2+12=21$ dimensions, from the diagonal pairs and the opposite gap pairs. Imposing swap invariance leaves one dimension by the preceding proof. There is a useful coordinate check. In the matrix-unit basis put $v=\operatorname{vec}(I_4)$, and let $F$ implement transposition. A generator of the fixed line has coefficient matrix
\[
 K=F-vv^{\mathsf T}/4,\qquad K^2=I_{16}-vv^{\mathsf T}/4.
\]
Indeed $\sum_{i,j} E_{ij}\otimes E_{ji}$ is invariant under simultaneous conjugation and the subtraction removes the scalar component. The Hilbert--Schmidt squared norm of $K$ is $15$. Contracting the orthogonal projector onto $\operatorname{vec}(K)$ gives $K^2/15$, hence $I/15$ on traceless matrices.

For this clock the first open set requires $15$ waits and $14$ swaps. An exact check at $t_j=j/16$ is included in the source. Write the product as $T_{t_1}\Sigma\cdots\Sigma T_{t_{15}}$. Up to a common scalar, its right-translated derivative columns are the conjugates of $4H-15I$ by the prefixes ending just before the corresponding waits. Their entries lie in $\mathbb Z[1/2,\exp(-2\pi\ii/272)]$. Reduce the root to $3^5$ of order $272$ modulo $1361$. In row-major order, dropping the last entry of each column gives determinant $916$ modulo $1361$. This certifies full rank in characteristic zero.

Full rank need not imply good numerical conditioning. Use the Euclidean norm on the times and the Hilbert--Schmidt norm on traceless Hermitian generators. The ratio $\kappa$ of the largest to smallest singular value at $t_j=j/16$ satisfies $8.2\cdot10^7<\kappa<8.4\cdot10^7$. For the same clock and the same number of instructions,
\[
  16(t_1,\ldots,t_{15})=(8,4,15,10,12,12,15,3,15,14,15,13,13,15,8)
  \quad\Longrightarrow\quad 409<\kappa<410.
\]
These bounds concern the local control map only.

Here are details of the rational check in the source. Form the Gram matrix of the $15$ conjugates of $4H-15I$. Round real and imaginary parts of the wait entries and each updated prefix to a grid of mesh $10^{-30}$. Machin's formula for $\pi$ and Taylor bounds for sine and cosine give errors below $2\cdot10^{-30}$ per component of a wait. Each exact step is unitary. The Frobenius error $e$ of a prefix therefore grows to at most $(1+10^{-29})e+2\cdot10^{-29}$ per step, remaining below $10^{-27}$. Since $\|4H-15I\|_F=\sqrt{460}$, each conjugate has error below $10^{-25}$ and the Gram matrix has operator error below $10^{-21}$. The script bounds both extreme eigenvalues by testing positive definiteness and negative determinants at rational shifts with this error margin. The square root of their ratio gives $\kappa$.

\paragraph{Why the global length depends on the clock.}
Replace $T_t$ by $T_{\eta t}$ for $0<\eta<1$ in this example. The scaled signed gaps remain distinct modulo $17$ and separated from zero. The commutant argument still gives visibility and the same Ces\`aro mean. Yet in a bi-invariant metric each word of length $L$ lies within $\eta L\|Z\|$ of the identity or the swap, by replacing all waits by identities. A target outside those two points rules out a global bound uniform in $\eta$.

\begin{proof}[Completion of Theorem~\ref{main}]
Apply Lemma~\ref{period} to each nontrivial $X$. Here $r=d^2=s$ and the limiting ratio $1/(r^2-1)$ exceeds $1/r^2$. This gives $1\Rightarrow3$. Section~\ref{padding} proved $3\Rightarrow2\Rightarrow1$, and Section~\ref{actual} established the control assertion.
\end{proof}

\Needspace{15\baselineskip}
\subsection{Persistence after local measurement and preparation}
There is a related test with no numerical dimension threshold. Choose a local channel $M$ which measures a finite outcome, discards its input and prepares a fixed state for each label. Use the same channel independently on both copies, writing $D=M\otimes M$ for this physical procedure. Its range lies in the span of products even before tomography.

\begin{theorem}[Persistence after local replacement]\label{replace}
Full complex quantum theory is equivalent to the existence of a cofinal collection of nontrivial types $X$ with the following property. On each $XX$ there is one clock and one replacement $D=M\otimes M$ such that
\begin{equation}\label{persistence}
 \lim_{N\to\infty}\frac1N\sum_{j<N}\E\big[(bDG_j x)^2\big]>0
\end{equation}
for every nonzero state difference $x$ and every nonconstant binary outcome $b$ on the square. The clock and replacement may depend on $X$, but must serve all such pairs.
\end{theorem}
\begin{proof}
The second moment gives existence of the limit. The vectors $Dgx$ for all words span $W_B$ for every $x\ne0$, since otherwise some binary row would annihilate them. Thus $D|_{W_B}$ is onto and hence invertible. Applying its linear inverse to the span shows that the word orbit of each nonzero difference already spans $W_B$, giving visibility. Normalization gives full rank of $D$ on $V_B$, forcing $d_B=r^2$. A single positive mean square rules out decay in Lemma~\ref{survive}. The padding and arc arguments in Theorem~\ref{main} apply.

Conversely use Lemma~\ref{period}. Take $d^2$ linearly independent effects summing to the identity by perturbing $I/d^2$ in the directions of a small centered simplex spanning the traceless matrices. Reprepare linearly independent normalized states at these labels. This makes $M$ and $D$ invertible. In the Hilbert--Schmidt metric, the Haar average of $gxx^{\mathsf T}g^{\mathsf T}$ on $W_B$ is scalar by irreducibility and equals $\|x\|^2 I/m$ by its trace. Hence \eqref{persistence} has value $\|bD|_{W_B}\|^2\|x\|^2/m>0$.
\end{proof}

If $M$ prepares $\sigma_i$ on label $i$, the final score can be implemented by accepting labels $i,j$ with probability $b(\sigma_i\otimes\sigma_j)$. Nonconstancy of $b$ in the theorem is assessed on the entire joint state space.
For a direct estimator at fixed word $g$, choose a fair sign $\xi$ and prepare $\rho$ for $+1$ or $\sigma$ for $-1$. If $Y$ is the binary output after $Dg$, then $2\xi Y$ has conditional mean $bDgx$. Multiply two independent scores obtained with that same word to estimate the square in \eqref{persistence}. The replay experiment of Theorem~\ref{main} instead sends the system through the word twice without an intermediate measurement.

\section{One clock at every width}\label{width}
A nontrivial type $A$ is a generator if every type is a tensor factor of a finite power of $A$. Write $d_n=\dim_{\R}V_{A^n}$. A single two-site device now gives a criterion involving only the exponential rate of the replay signal.

\begin{theorem}[One clock]\label{one}
Suppose $A$ is a generator. Full complex quantum theory is equivalent to the following condition. There is a clock on $AA$ whose placements on each extension $A^n$ are continuous families satisfying $T_0=I$ and the semigroup law on that extension. On an unbounded set of widths $\mathcal N\subseteq\{2,3,\ldots\}$ sample independently at each step, uniformly from the $2(n-1)$ adjacent placements of the unit wait and the swap. Require visibility at each of these widths. For one nonzero initial contrast per width, write $R_n^{\rm rep}$ for the mean in \eqref{replay} on that register. Require
\begin{equation}\label{root}
 \limsup_{\substack{n\to\infty\\ n\in\mathcal N}}
       \big[(R_n^{\rm rep})_+\big]^{1/n}\ge 1/d_1,\qquad t_+=\max\{t,0\}.
\end{equation}
The mean over word lengths is taken first. For the chosen contrast one can use the same two local inputs, the same blank on the remaining wires and the same local detector at all widths.
\end{theorem}
\begin{proof}
The right side of \eqref{root} is positive. Take a subsequence attaining the limsup, with positive replay throughout. Proposition~\ref{signed} gives $R_n^{\rm rep}=1/(d_n-1)$ there, and all letters at these widths preserve volume. For every fixed $k$ independence of preparations gives
\[
           d_n\ge d_k^{\lfloor n/k\rfloor}d_1^{n\bmod k}.
\]
Thus the left side of \eqref{root} is at most $d_k^{-1/k}$. Since $d_k\ge d_1^k$, equality holds for all $k$. Local tomography follows by spanning on powers and padding factors as before. Some placed wait acts nontrivially, since swaps alone fix the difference of two distinct identical-product preparations. Such a swap-invariant line would be proper, since $d_n\ge d_1^n\ge4$. On these widths every intermediate wait preserves volume by the factorization in Section~\ref{padding}. The resulting nonconstant arc and the finite lists on the cofinal positive subsequence satisfy Theorem~\ref{volume}.

For the converse use $H,S$ of Lemma~\ref{period} on the pair but choose $U_t=\exp(-2\pi\ii\sqrt2\,t H)$. The positive integer samples are dense in the full one-parameter subgroup by irrational rotation. The Lie algebra of the closure contains $\ii H$ and $\ii SHS$, up to scalar terms. The gap and commutator argument of Lemma~\ref{period} gives the full projective unitary group on that pair. Swaps route these operations to any pair.

To extend this argument to larger registers, use induction as in \cite[p.~17]{orbit}. Suppose the first $n-1$ wires already have full unitary closure. Across the cut separating the last wire, the complexified Lie algebra contains the local traceless algebras on both sides. A two-wire generator supplies a nonzero simple tensor of traceless matrices across the cut. Independent conjugations span the tensor product of both traceless spaces, since each adjoint representation is irreducible by simplicity. These three summands exhaust the traceless matrices. This proves the induction. Consequently \eqref{indicator} gives $R_n^{\rm rep}=1/(d_1^n-1)$ for any initially nonzero contrast, yielding \eqref{root}.
\end{proof}

\section{What the hypotheses exclude}\label{sharp}

\subsection{One extra direction on a square}
The failure of local tomography in real quantum theory is well known \cite[Section~4]{hardy}. We show that this failure can coexist with visibility for a clock and swap. On powers of a real two-level system (a rebit), let $X$ have real Hilbert dimension $d=2^k$, $k\ge1$, and put $s=d^2$. Real density matrices span real symmetric matrices. On $XX$ the two distinct states
\[
 z_\pm=\frac{I\otimes I\pm J\otimes J}{d^2},\qquad
 J=\operatorname{diag}(J_0,\ldots,J_0),\qquad
 J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
are positive because $J\otimes J$ is a symmetric involution. Its pairing with any product of symmetric matrices vanishes. Thus tomography fails on this cut.

Nevertheless one can choose a reversible clock with visibility on every such square. Decompose $\R^s$ into oriented coordinate two-planes and take a rotation clock whose unit-time angles in turns, together with $1$, are rationally independent. Its positive sampled powers are dense in the torus of independent plane rotations, since each nontrivial character has zero Ces\`aro average. Denote the plane generators by $L_i$. The swap $S$ has $d(d-1)/2$ negative eigenvalues.

Choose coordinates so that for every $i\ne j$, the mixed block of $SL_i S$ between planes $i,j$ has nonzero projections on both real two-dimensional frequency spaces of the torus there. To verify that such a choice exists, first treat one pair. Interchange its first axes and distribute the remaining signs diagonally to give the required multiplicities. The resulting mixed block has rank one. Written on $\C$ as $z\mapsto az+b\bar z$, it has $a,b\ne0$, giving the difference and sum frequencies. Each nonvanishing condition holds on an open dense set of orthogonal basis changes by real analyticity on the special orthogonal group. A reflection commuting with the original swap can adjust the determinant of any basis change. Take the finite intersection.

The Lie algebra of the closure contains $L_i,SL_iS$. Projection by torus averaging isolates the frequency spaces for the different unordered pairs and their two signs. Each nonzero component spans its plane under rotations. Together with the $L_i$ these give $\mathfrak{so}(s)$. On traceless symmetric matrices every map commuting with $\mathrm{SO}(s)$ is scalar. Indeed the stabilizer of a unit vector $v$ fixes precisely the line through $vv^{\mathsf T}-I/s$, and the orbit of that matrix spans. This proves visibility and gives scalar commutant. Equation~\eqref{indicator} yields
\[
               r=d(d+1)/2,\qquad R_X=\frac{1}{d^2(d^2+1)/2-1}.
\]
The excess dimension is $d_{XX}-r^2=[d(d-1)/2]^2$. In particular positivity of replay with visibility is insufficient even on a cofinal collection. At $d=2$ the bound $1/r^2$ is attained with a hidden direction. This equality rules out a non-strict inference on a single square. The distinction matters when one tests an entire family.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Elementary system & $r$ & $r^2$ & $d_{XX}$ & Replay & Threshold\\
\midrule
Real two-level system & 3 & 9 & 10 & $1/9$ & $1/9$\\
Complex two-level system & 4 & 16 & 16 & $1/15$ & $1/16$\\
Real four-level system & 10 & 100 & 136 & $1/135$ & $1/100$\\
Complex three-level system & 9 & 81 & 81 & $1/80$ & $1/81$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A weaker test across sizes}
\begin{corollary}\label{slack}
On a cofinal collection the threshold in condition 2 of Theorem~\ref{main} can be replaced by $R_X\ge 1/(r^2-1+Cr)$ for any one finite constant $C\ge0$ independent of $X$. In particular, $R_X\ge 1/r^2$ on the whole family suffices, by taking $C=1$.
\end{corollary}
\begin{proof}
Put $h(Y,Z)=d_{YZ}-d_Yd_Z$. This is the dimension annihilated by all products of local rows. The hypothesis gives $h(X,X)\le Cr$. For a cut $X=DE$,
\[
                    h(X,X)\ge h(D,E)d_Ed_D .
\]
Indeed, place the hidden subspace on $D_1E_2$ and vary the remaining $E_1,D_2$ independently. Products of separating rows on these three blocks prove injectivity. Contracting a product test across $X_1|X_2$ against fixed states on $E_1,D_2$ leaves a product test on $D_1E_2$, by the same event identities as in Section~\ref{padding}. It therefore annihilates the hidden space. Linearity extends this to the entire indicated subspace.

If $h(A,B)>0$, cofinality supplies tested $X=ABZ$ with $z=d_Z$ arbitrarily large by requiring additional powers of a nontrivial type. Put $s=d_{AB}z\le r$. The cut $(AB)|Z$ gives $h(X,X)\ge(r-s)s$. Placing the hidden direction on $A_1B_2$ and varying $B_1Z_1$ and $A_2Z_2$ independently also gives $h(X,X)\ge d_{BZ}d_{AZ}\ge d_A d_B z^2$. For $r>2s$ the first bound gives $h(X,X)/r>s/2$. Otherwise the second gives $h(X,X)/r\ge d_A d_Bz/(2d_{AB})$. Both contradict the uniform bound. Local tomography now holds and positive replay suffices for the rest of Theorem~\ref{main}. The converse follows from Lemma~\ref{period}.
\end{proof}

\subsection{What exact data at finitely many lengths determine}\label{finitewords}
The mean in \eqref{replay} uses arbitrarily long sequences. With an upper bound on the joint dimension we can recover it algebraically from exact expectations. The length bound uses classical finite-dimensional realization theory. Compare \cite{wolf} and the distinguishing-word bound in \cite[Theorem~2.3]{kiefer}. Here the common list gives a bound on the unknown dimension before we evaluate the mean.

\begin{corollary}[A bounded list of word lengths]\label{finitecor}
Suppose a positive integer $M$ bounds $m=d_{XX}-1$ on one square. The $2M^2$ exact expectations $R_0,\ldots,R_{2M^2-1}$ for a fixed contrast determine its replay mean without knowledge of the matrices of the two letters.

In condition 2 of Theorem~\ref{main}, set $n=r^2-1$ and $M=n^2$ separately for each $X$. One can equivalently require on each tested square that
\begin{enumerate}
\item there is a single list of at most $M$ words of length at most $n-1$ such that every pair in the visibility condition has a witness on the list, and
\item for one contrast the mean recovered from the above expectations exceeds $1/r^2$.
\end{enumerate}
The cofinality and clock requirements are unchanged. Both conditions refer to the same clock. The list may include the empty word. Each $R_j$ still averages over \emph{all} words of length $j$ with the specified sampling law.
\end{corollary}
\begin{proof}
Write $D=M^2$. By the second-moment formula, for $|z|<1$,
\[
 f(z)=\sum_{j\ge0}R_j z^j
     =\varphi\big((I-zP)^{-1}\big)=a(z)/c(z),
 \qquad \deg a<D,\quad \deg c\le D,\quad c(0)=1 .
\]
Here $P$ acts in dimension $m^2\le D$, so the bounds follow by the adjugate formula. Solve the linear equations making the first $2D$ coefficients of $c(z)\sum_{j<2D}R_jz^j-a(z)$ zero. A solution exists. Any two solutions give the same quotient, since the difference after cross-multiplication has degree below $2D$ and vanishes to order $2D$. Power boundedness of $P$ gives $\lim_{z\uparrow1}(1-z)(I-zP)^{-1}=\Pi$ by the decomposition in \eqref{finite}. Thus $\lim_{z\uparrow1}(1-z)f(z)$, evaluated after cancellation, is the desired mean. Independently, the difference of two candidate sequences is a linear functional of powers of $P_1\oplus P_2$. Its dimension is at most $2D$, so Cayley--Hamilton extends agreement of the first $2D$ terms to all terms.

Suppose first that a common list as stated exists. For any fixed $0\ne x\in W_B$ its images on the list span $W_B$. Otherwise a nonzero annihilating row, realized up to scale by a binary test as in Section~\ref{signal}, would have no witness. Hence $m\le M$ \emph{before} applying the threshold. The recovered mean is the actual mean, and the two conditions imply condition 2 of Theorem~\ref{main}.

Conversely, condition 2 gives $m=n$ by \eqref{dimension} and the product lower bound. For every $x\ne0$, words of length at most $n-1$ already send $x$ to a spanning set by the growth argument of Section~\ref{signal}. Choose a basis of the linear span of the \emph{matrices} of these short words, using words from that set. It has at most $n^2$ elements, independently of $x,b$. If $bgx$ vanished on this basis, it would vanish on every short word, a contradiction.
\end{proof}

For $r=4$, as for a qubit, $n=15$. The list has at most $225$ words of length at most $14$. The general recovery bound uses $101\,250$ lengths including $R_0=1$, which is known. We make no claim of minimality for replay. Checking the common list still quantifies over \emph{all} joint differences and tests. Exact expectations and finite samples are different resources.

\paragraph{A check using additional word measurements.}
One can reduce the longest sequence if individual concatenations are accessible in addition to replay averages. Retain the common-list hypothesis with words $g_i$ and fix any $bx\ne0$. Form the finite Hankel blocks
\[
 H_{ij}=\frac{b g_i g_j x}{bx},\qquad
 H^a_{ij}=\frac{b g_i a g_j x}{bx},\qquad a\in\{T,\Sigma\}.
\]
The common list gives both a spanning family of columns $g_jx$ and a spanning family of rows $bg_i/(bx)$, by varying the test and the difference, respectively. Thus $H=OC$, $H^a=OaC$ with both factors of rank $m$. For any nonsingular $m$-row, $m$-column minor $H_{I,J}$,
\[
        \operatorname{rank}H=m,\qquad
        H_{I,J}^{-1} H^a_{I,J}=C_J^{-1}aC_J .
\]
This is the standard Hankel realization \cite{kiefer,bhp}. The same similarity transformation appears in linear gate set tomography \cite[Eqs.~(16)--(27)]{lgst}. In this realization the transformation acts on the space of differences. The matrix $C_J$ consists of the selected columns of $C$. The initial column in this basis is $H_{I,J}^{-1}(bg_ix/(bx))_{i\in I}$ and the output row is $(bg_jx/(bx))_{j\in J}$. This independently recovers all replay expectations.

For the \emph{same} clock and a verified common list, a purely algebraic version of the strict replay test is
\[
 \operatorname{rank}H=n,\qquad
 \dim\ker\!\left(I-\tfrac12(\widehat T\otimes\widehat T+
              \widehat\Sigma\otimes\widehat\Sigma)\right)=1,
 \qquad \widehat a=H_{I,J}^{-1} H^a_{I,J}.
\]
Indeed, a positive mean excludes decay in Lemma~\ref{survive}. Equation~\eqref{indicator} then leaves one symmetric and no alternating fixed tensors, and the strict threshold forces $m=n$. Conversely, in the decay case $P^j\to0$, so a fixed line excludes that case. In the compact case the fixed space of $P$ is the common fixed space by the equality argument in Proposition~\ref{signed}. The invariant symmetric line always exists. A one-dimensional fixed space therefore gives $R_X=1/m$ by \eqref{indicator}, and $m=n$ gives the strict threshold. The inserted-letter sequences have length at most $2n-1$, which is $29$ for a qubit. These experiments permit unequal words on the two sides of the inserted letter, unlike replay. The bound concerns data acquisition and is independent of the control length in Section~\ref{actual}.

Full Hankel rank for one contrast alone cannot certify the common-list hypothesis. For example, let $G$ cyclically permute the three coordinate vectors in $\R^3$. With $x=e_1$, $b=e_1^{\mathsf T}$ and list $I,G,G^2$, the Hankel block is a permutation matrix of rank three. Yet every word fixes $(1,1,1)^{\mathsf T}$, which the nonzero row $(1,-1,0)$ annihilates.

\subsection{Visibility, continuity and finite resolution}\label{resolution}
The identity clock in a classical bit theory gives $G_j^2=I$ on every square and passes the numerical threshold. The swap alone fails visibility. A different obstruction remains when the discrete gates act irreducibly.

Use the countable circuit example of \cite[Section~5]{orbit}. On finite qubit registers allow all preparations, countable dense unitary gate groups, a countable menu of primitive destructive measurements including an exact bit and a finite informationally complete measurement, and finite circuits with conditioning, routing and classical randomization. Include the sampled gates of Lemma~\ref{period} at each size and close the gate lists under placements and inverses. These are countably many additions. The discrete words have exactly the ideal replay statistics. Only countably many unitary channels are actual on any fixed register. To see this, fix the external random choices at every node of the finite circuit tree, including unvisited nodes. Preload the preparations for all branches as a finite program. Each remaining circuit description defines one fixed quantum processor. Extremality of a unitary channel forces each positive-weight classical choice in an exact randomized implementation to give that same channel. Distinct exact unitary channels require orthogonal program supports \cite{nc}. Indeed, a pure program $a$ implementing $U_a$ gives a dilation $\psi\mapsto U_a\psi\otimes e_a$ by purity and linearity. For two programs, preservation of inner products implies $\langle a|b\rangle I=\langle e_a|e_b\rangle U_a^*U_b$. Every unit vector in a mixed program's support can occur with positive probability in a decomposition, so extremality extends this argument to mixed programs. Only finitely many unitary channels are possible per fixed circuit description. There are only countably many descriptions. Thus dropping actual continuous availability loses the deterministic conclusion, even when all sampled words are retained.

There are also continuous clocks in this theory that pass visibility and approximate the ideal probabilities on every fixed finite window. Let $\mathcal D$ reset to the maximally mixed state and take
\[
 T_t^{(\gamma)}=e^{-\gamma t}\Ad_{U_t}+(1-e^{-\gamma t})\mathcal D,\qquad \gamma>0.
\]
These maps form a semigroup. For $t>0$ they lie in the relative interior of the convex hull of all unitary conjugations, because $\mathcal D$ is their Haar barycenter with full support. Indeed a supporting functional attaining its maximum at that barycenter is constant on the group. Each such point lies strictly inside a small simplex in the relative affine space of the hull, with vertices in the hull. Approximating its vertices by finite mixtures from the dense subgroup while retaining the point inside proves exact availability by randomization.

On differences each unit wait multiplies the ideal action by $e^{-\gamma}$, preserving visibility. A word with $k$ waits therefore has its replay contrast multiplied by $e^{-2\gamma k}$. In the Hilbert--Schmidt metric put $M_b=\|b|_W\|\|x\|/|bx|$ and $a_\gamma=(1+e^{-2\gamma})/2$. Averaging the attenuation over the binomial count gives
\[
 |R_j^{(\gamma)}|\le M_b a_\gamma^j,\qquad
 |R_j^{(\gamma)}-R_j^{(0)}|\le M_b(1-a_\gamma^j)\le M_b\gamma j .
\]
The mean vanishes at every $\gamma>0$, yet each fixed window converges to the ideal data as $\gamma\downarrow0$. The former invariant tensor is now an eigenvector of $P_\gamma$ of eigenvalue $a_\gamma$. Thus the reduced inverse in \eqref{finite} has norm at least $(1-a_\gamma)^{-1}$, which diverges as $1/\gamma$. This explains precisely why the finite-length calculation is not uniformly stable.

\Needspace{15\baselineskip}
\section{Conclusion}
Replaying the same word measures a property of the joint dynamics. Under visibility a positive mean fixes the joint dimension from one contrast. For $r=d_X$, the values for zero and one hidden coordinate are $1/(r^2-1)$ and $1/r^2$. Their gap is $1/[r^2(r^2-1)]$. Equality at the lower value is realized by two rebits. Across a cofinal family, a hidden direction would be replicated on larger systems, which explains why the non-strict bound suffices there.

The inference from the readout to the state space requires visibility for all joint differences and tests, even when the numerical readout is local. The continuous availability of intermediate waits turns dense control into exact implementation of finite instruments. The countable circuit model reproduces the sampled gates while missing most exact unitary channels. It can nevertheless approximate every finite instrument on fixed registers by approximating the dilation unitary in Section~\ref{actual}. Its damped clocks also show why resolving the dimension gap over a bounded window cannot certify the long-time mean without a uniform convergence bound.

\appendix
\section{Exact heralded instruments from dense control}\label{program}
\setcounter{theorem}{0}
\renewcommand{\thetheorem}{A.\arabic{theorem}}
\providecommand{\theHtheorem}{}
\renewcommand{\theHtheorem}{appendix.A.\arabic{theorem}}

The clock in Theorem~\ref{main} supplies a continuum of actual controls. Under the weaker infinitude hypothesis of Theorem~\ref{volume}, Proposition~\ref{geometry} guarantees density. We show that density suffices for an exact common success probability arbitrarily close to one. The example in Section~\ref{resolution} explains the restriction on that probability.

Feedback can raise the probability of an exact programmed gate \cite[Section~V]{hillery}. A related construction programs unitaries near a center by choosing the coefficients of a program vector for a prescribed row of blocks \cite[Supplement, Section~S1]{memory}. Here the desired dilation may be unavailable. We choose an available approximation and solve for a program state that corrects its projected amplitude for all outcome labels at once. The register sizes stay fixed while the approximating unitary may vary.
\begin{proposition}[Correction by a prepared state]\label{herald}
Suppose the state spaces and their products are compatibly complex quantum, local tomography holds and actual unitary conjugations are dense on a cofinal collection of types. For any finite quantum instrument $(M_i)$ and any $0<p<1$, one actual instrument realizes all branches $pM_i$ together with a failure outcome. At fixed input and output types and outcome count, the program, flag and padding registers can be chosen independently of the target and of $p$.
\end{proposition}
\begin{proof}
Let $X$ be the input and $Y_0$ the prescribed output, with $d=\dim\HH_X$ and $d_0=\dim\HH_{Y_0}$. There are at most $dd_0$ Kraus operators per outcome in a minimal representation. Choose a readable flag register $F_0$ large enough for all these labels as in Section~\ref{actual}, set $Y=Y_0 F_0$ and define the isometry
\[
       V\psi=\sum_{i,a} K_{ia}\psi\otimes f_{ia}\ \in\HH_Y .
\]
Choose a binary effect $E$ on a type $D$ with both a certain and an impossible input. If $b=\dim\HH_D$ and $h=\operatorname{rank}E$, then $1\le h<b$ and $1$ is an eigenvalue. Choose $K=D^l$ with $k=b^l>d^2h^l$.

Choose a padding type $Z$ so that $XYKZ$ belongs to the dense collection, up to permutation. Write $Y'=YZ$, $m'=\dim\HH_{Y'}$, and append a fixed pure blank to $V$ to obtain $V'$. After an actual unitary on $XY'K$, test $K$ for $l$ affirmative results and discard $XK$. In the output order $Y',X,K$ define
\[
 F=I_X\otimes E^{\otimes l},\qquad S=\HH_{Y'}\otimes\operatorname{supp}F,\qquad
 s=\dim S=m'dh^l .
\]
For a unit eigenvector $f$ of $F$ at one put $W=V'\otimes f$. The input program on $Y'K$ has dimension $m'k\ge 1+ds$.

Put $\eta=(1-p)/2$ and $q=1-\eta$, so $p<q<1$. Specify the rows of a mathematical unitary $U_0$ projected to $S$. Choose an orthonormal program basis consisting of a blank vector, $ds$ correction vectors and surplus vectors. Their respective blocks from $\HH_X$ to $S$ are
\[
 A_0=\sqrt q\,W,\qquad
 A_{ji}=d^{-1/2}(I_S-qWW^*)^{1/2}|j\rangle\langle i|,
 \quad 1\le j\le s,\quad 1\le i\le d,
 \qquad A_{\rm surplus}=0 .
\]
Summing the correction blocks gives $\sum_{ji} A_{ji}A_{ji}^*=I_S-qWW^*$. Thus $\sum_a A_aA_a^*=I_S$, allowing unitary completion. On the correction coordinates the map $L_0:a\mapsto\sum_{ji}a_{ji}A_{ji}$ is invertible onto the space of matrices from $\HH_X$ to $S$. Its smallest singular value for the Hilbert--Schmidt norm is at least $\sqrt{(1-q)/d}$.

Choose an actual unitary representative $U$ within operator norm $\delta$ of $U_0$, adjusting the global phase. Write $L,A'_0$ for the new correction map and blank block. For any unit program vector $z$, with $P_S$ the orthogonal projection onto $S$,
\[
    \sum_{i=1}^d\|P_S(U-U_0)(|i\rangle\otimes z)\|^2\le d\delta^2 .
\]
This gives $\|L-L_0\|,\|A'_0-A_0\|_{\rm HS}\le\sqrt d\,\delta$. For $d\delta<\sqrt{1-q}$ solve
\[
 a=L^{-1}(A_0-A'_0),\qquad
 \|a\|\le\frac{d\delta}{\sqrt{1-q}-d\delta}.
\]
Since every normalized state of the program register can be prepared, we can use the pure state with vector $(|0\rangle+a)/\sqrt{1+\|a\|^2}$. Its projected amplitude is exactly $\sqrt{q/(1+\|a\|^2)}\,W$. For this program density matrix $P_a$ the unnormalized output before reading the flags is
\[
              \Tr_{XK}\!\left[(I_{Y'}\otimes F)\,U(\rho\otimes P_a)U^*\right]
                =\frac{q}{1+\|a\|^2}\, V'\rho V'^* .
\]
Indeed $F$ fixes $f$ and vanishes off its support, so the partial trace eliminates the remaining terms even for a nonprojective effect. Choose $\delta\le(1-p)/(4d)$. Then $\|a\|\le\sqrt{\eta}/(2-\sqrt{\eta})\le\sqrt{\eta}$ and
\[
                   p'=\frac{q}{1+\|a\|^2}\ge\frac{1-\eta}{1+\eta}>p .
\]
Keep each success with probability $p/p'$ using an independent coin, read the flags, discard the extra factors and combine the failures. All successful branches have the required common scale $p$.
\end{proof}

For an instrument with $N$ outcomes, choosing $F_0$ for $Ndd_0$ labels fixes all register sizes before the instrument and $p$ are specified. The approximating unitary, program state and acceptance coin can depend on the target and on $p$. The construction gives no uniform bound on their synthesis cost and does not require a single processor for all instruments.

\begin{corollary}[Dense purification]\label{dense}
Suppose local tomography holds, every type has a dense set of marginals of bipartite pure states, and the reversible closures are transitive on pure states on every type. Auxiliary types may vary with the approximated state and precision. Then every finite quantum instrument admits the simultaneous realization of Proposition~\ref{herald} for every $0<p<1$.
\end{corollary}
\begin{proof}
Local tomography identifies channels on extensions by their isolated actions. This gives the local equivalence hypothesis of \cite[Theorem~1]{densegeometry}, which supplies compatible matrix geometry. The remaining issue is density of actual unitaries. The closure of physical reversibles on a type of matrix size $d\ge2$ is a compact subgroup of $\PU(d)$ by the completely positive inverse argument. Its full lift to $\UU(d)$ contains all phases and is transitive on the unit sphere. Its identity component is transitive too, since a connected sphere cannot split into two or more disjoint compact orbits of a finite orbit decomposition. Take a real basis of the component's Lie algebra as driftless generators. Products of their one-parameter groups generate the component by the inverse function theorem. The sphere controllability criterion \cite[Theorem~4]{control} gives derived algebra $\mathfrak{su}(d)$ or, for even $d$, $\mathfrak{sp}(d/2)$ in its defining representation.

On a square the proper symplectic possibility would provide a nonzero alternating complex bilinear form invariant under the derived algebra, hence under both local derived algebras by independent composition. The local derived algebras lift into the joint derived algebra because the independent local group actions lift, and the Lie algebra embeddings preserve brackets. The local representation of the derived algebra is irreducible in either case. Schur's lemma gives at most one invariant bilinear form up to scale, symmetric or alternating if it exists. Taking invariants first under one local copy and then under the other forces the joint form to be a multiple of the tensor square of that form, which is symmetric in either case. Thus each square has full projective unitary closure. Squares form a cofinal collection, so Proposition~\ref{herald} applies.
\end{proof}

\Needspace{10\baselineskip}
\phantomsection
\pdfbookmark[1]{Data availability and disclosure}{declarations}
\paragraph{Data availability.}
The \LaTeX{} source includes a Python~3 script after \verb|\end{document}|. Copy the lines between \verb|BEGIN CHECKS| and \verb|END CHECKS|, remove the initial \verb|% | from each line and run with SymPy and assertions enabled. The script checks the gaps for $2\le d\le12$, the contractions $I/15$ and $I/9$, the two-qubit derivative certificate modulo $1361$ and both bounds on the Jacobian condition number. For two rebits it uses plane generators on axes $(1,2)$ and $(3,4)$ and a swap exchanging axes $1,3$. It also checks the field dimension identity, finite recovery with and without attenuation, and the inserted-letter calculation. These are exact checks on examples and algebraic identities.
\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples, literature searches, drafting and \LaTeX{} preparation.

\begingroup\small
\phantomsection
\pdfbookmark[1]{References}{refs}

\endgroup
\end{document}